\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,graphicx,natbib}
\usepackage{tabularx}
\usepackage{color}
\definecolor{lemmatalink}{rgb}{0.1,0.25,0.55}
\usepackage[colorlinks,allcolors=lemmatalink]{hyperref}

\newsavebox{\lemmatabox}
\newcommand{\lemmatafit}[2][\linewidth]{\sbox{\lemmatabox}{$\displaystyle #2$}%
  \ifdim\wd\lemmatabox>#1\resizebox{#1}{!}{\usebox{\lemmatabox}}\else\usebox{\lemmatabox}\fi}
\newsavebox{\lemmatatablebox}
\newcommand{\lemmatatable}[3]{\sbox{\lemmatatablebox}{\begin{tabular}{#1}#3\end{tabular}}%
  \ifdim\wd\lemmatatablebox>\linewidth\begin{tabularx}{\linewidth}{#2}#3\end{tabularx}\else\usebox{\lemmatatablebox}\fi}
\newsavebox{\lemmatacellbox}
\newcommand{\lemmatacellmath}[1]{\sbox{\lemmatacellbox}{$#1$}%
  \ifdim\wd\lemmatacellbox>\linewidth\resizebox{\linewidth}{!}{\usebox{\lemmatacellbox}}\else\usebox{\lemmatacellbox}\fi}

\DeclareUnicodeCharacter{2074}{\ensuremath{^{4}}}
\DeclareUnicodeCharacter{2081}{\ensuremath{_{1}}}
\DeclareUnicodeCharacter{2082}{\ensuremath{_{2}}}
\DeclareUnicodeCharacter{2088}{\ensuremath{_{8}}}
\DeclareUnicodeCharacter{2113}{\ensuremath{\ell}}
\DeclareUnicodeCharacter{2207}{\ensuremath{\nabla}}
\DeclareUnicodeCharacter{2212}{\ensuremath{-}}
\DeclareUnicodeCharacter{2229}{\ensuremath{\cap}}
\DeclareUnicodeCharacter{2264}{\ensuremath{\le}}
\DeclareUnicodeCharacter{2265}{\ensuremath{\ge}}
\DeclareUnicodeCharacter{2461}{\mbox{\textcircled{\scriptsize 2}}}
\DeclareUnicodeCharacter{2462}{\mbox{\textcircled{\scriptsize 3}}}
\DeclareUnicodeCharacter{03A9}{\ensuremath{\Omega}}
\DeclareUnicodeCharacter{03B5}{\ensuremath{\varepsilon}}
\DeclareUnicodeCharacter{03BB}{\ensuremath{\lambda}}
\DeclareUnicodeCharacter{03BC}{\ensuremath{\mu}}
\DeclareUnicodeCharacter{03BD}{\ensuremath{\nu}}
\DeclareUnicodeCharacter{207B}{\ensuremath{^{-}}}
\DeclareUnicodeCharacter{221A}{\ensuremath{\surd}}
\DeclareUnicodeCharacter{222A}{\ensuremath{\cup}}
\newtheorem{theorem}{Theorem}
\newtheorem*{theorem*}{Theorem}

\newtheorem{lemma}{Lemma}
\newtheorem*{lemma*}{Lemma}

\newtheorem{proposition}{Proposition}
\newtheorem*{proposition*}{Proposition}

\newtheorem{corollary}{Corollary}
\newtheorem*{corollary*}{Corollary}

\newtheorem*{conjecture*}{Conjecture}

\newtheorem*{claim*}{Claim}

\newtheorem*{definition*}{Definition}

\newtheorem*{assumption*}{Assumption}

\newtheorem*{notation*}{Notation}

\newtheorem*{observation*}{Observation}

\newtheorem*{remark*}{Remark}

\newtheorem{example}{Example}
\newtheorem*{example*}{Example}

\newcommand{\lemmatatag}{}

\title{Exponential lower bounds for linear and semidefinite formulations and their approximations via bounded independence}
\author{Nico Pelleriti \and Sebastian Pokutta}
\date{}
\begin{document}
\maketitle
\begin{abstract}
A linear or semidefinite formulation of an optimization problem represents every feasible solution by one fixed point of a convex set and every instance by an affine function that takes the exact objective value at these points. We give a lower bounding technique for the size of such formulations, exact or approximate. It bounds the nonnegative rank and the positive semidefinite rank of slack matrices simultaneously, and it rests on a local-versus-global phenomenon: we encode the instances and a subset of selected solutions by strings that look uniformly random on every small set of coordinates, while the slack of each selected solution is negative at its own string. Instances of Max-E3-LIN-2 with one fixed sparse system matrix provide such encodings. As applications we obtain bounds of order \(\exp(\Omega(N))\) for linear and semidefinite formulations of symmetric \((1,2)\)-TSP within factor \(1.0088\), of graphic TSP within \(1.00588\), of maximum-weight stable set within every fixed factor on one bounded-degree graph per order, which proves the Sparse Graph Conjecture, and of Max-E3-LIN-2 and Max-3-SAT below the factors \(2\) and \(8/7\); nearly exponential bounds for explicit matroids with polynomial-time independence oracles; and a formulation-preserving gap amplification based on proofs of proximity, which turns shrinking gaps into constant ones.
\end{abstract}
\begin{center}\small
For the full entry, with the Lean formalization and its verification, see \url{https://lemmata.iol.berlin/abs/2612.00035}.
\end{center}

\phantomsection\label{lemmata-page-index}
\begin{quote}
\textbf{Note.}\enspace This entry presents the results of two papers by Nico Pelleriti and Sebastian Pokutta:
the main paper, \emph{Exponential lower bounds for linear and semidefinite formulations and their
approximations via bounded independence} \citetext{\citealp{pelleriti2026exponential}}, and the companion (PCP)
paper, \emph{Formulation-preserving PCPs and lower bounds for approximate linear programs}
\citetext{\citealp{pelleriti2026formulation}}. The entry states the results and explains the ideas behind them.
The proofs are in the Lean formalization and, in prose, in the papers. Theorem numbers without a
qualifier refer to the main paper; those of the companion paper are marked as such. Both papers are
being submitted to arXiv; their arXiv identifiers will be added here once they are available.
\end{quote}

How large must a single linear or semidefinite program be if it is to approximate \textbf{every}
instance of an optimization problem well? For exact optimization, Yannakakis's factorization
theorem \citetext{\citealp{yannakakis1991expressing}} reduces this question to the nonnegative rank of a slack
matrix, and exponential lower bounds are known for the correlation, cut, TSP and perfect
matching polytopes \citetext{\citealp{fiorini2015exponential}; \citealp{rothvoss2013matching}}. For \emph{approximate}
formulations the slack matrices typically have no zero entries at all, and the known
exponential bounds come from degree lower bounds for hierarchies, embedded into many instances
\citetext{\citealp{chan2016approximate}; \citealp{lee2015lower}; \citealp{kothari2021approximating}; \citealp{kothari2026exponential}}.

This entry gives a direct technique. It bounds the \textbf{nonnegative rank and the positive
semidefinite rank simultaneously}, it works with \textbf{one fixed instance structure} (one fixed
graph, one fixed system of equations), and it reaches problems that are \textbf{not constraint
satisfaction problems}, such as TSP and matroid optimization. It rests on a local-versus-global
phenomenon: the instances and the selected solutions are encoded by strings that look uniformly
random on every small set of coordinates, and yet the slack of each selected solution is
negative at its own string, a global feature that no small factorization can reproduce from
local information.

\section{Results at a glance}

\subsection{The technique}

\begin{center}
\lemmatatable{lll}{l>{\raggedright\arraybackslash}Xl}{
\hline
Result & What it says & Main paper \\ \hline
\hyperref[thm-bounded-independence-lower-bounds]{Rank lower bound} & The core of the technique. If the row strings and the column strings are \lemmatacellmath{2d}-wise uniform and every column is a polynomial of degree at most \lemmatacellmath{d} whose noisy value at the column's own string is at most \lemmatacellmath{-\delta}, then both ranks are exponential: \lemmatacellmath{\delta e^{c_1 d(1-\rho)^{3/2}}\le c_2\min\{\operatorname{rank}_+M,(\operatorname{rank}_{\rm psd}M)^2\}}. & Main Thm 1, Thm 3.1 \\
\hyperref[thm-bounded-independence-lower-bounds-approximation]{Approximation theorem} & The key that makes the rank lower bound work. After noise, a positive semidefinite matrix-valued function on the cube is close to a positive semidefinite polynomial of degree \lemmatacellmath{d}, with error exponentially small in \lemmatacellmath{d}. Applied to the factors of a small factorization, it shows that they cannot make the separating matrix very negative. & Thm 3.4 \\
\hyperref[cor-bounded-independence-lower-bounds-hamming]{Shifted Hamming matrices} & One of the first outcomes of the technique: \lemmatacellmath{\operatorname{ham}(u_x,v_y)/m-\eta} has both ranks \lemmatacellmath{\exp(\Omega(d\eta^{3/2}))} for \lemmatacellmath{2d}-wise uniform strings. & Cor 3.6 \\
\hyperref[thm-bounded-independence-lower-bounds-selected]{Selected solutions} & It suffices that the slack of one selected solution per column string is a sum of \lemmatacellmath{k}-juntas; all other solutions are unrestricted. & Thm 4.2 \\
\hyperref[cor-bounded-independence-lower-bounds-blocks]{Products of cones} & As a corollary, the bounds also hold for formulations over products of cones: block-diagonal semidefinite formulations with blocks of orders \lemmatacellmath{r_i} obey them with \lemmatacellmath{1+\sum_i r_i^2} in place of the size, and second-order cone formulations with \lemmatacellmath{1+q+4D}. & Cor 4.4 \\
\hline
}
\end{center}

\subsection{Sources of bounded independence and the base instance}

\begin{center}
\lemmatatable{lll}{l>{\hsize=1.540\hsize\linewidth=\hsize\raggedright\arraybackslash}X>{\hsize=0.460\hsize\linewidth=\hsize\raggedright\arraybackslash}X}{
\hline
Result & What it says & Main paper \\ \hline
\hyperref[lem-bounded-independence-lower-bounds-linear]{Linear maps} & If no \lemmatacellmath{t} rows of \lemmatacellmath{A} sum to zero, then \lemmatacellmath{b+Ay} is \lemmatacellmath{t}-wise uniform. & Lemma 5.1 \\
\hyperref[lem-bounded-independence-lower-bounds-regular]{Sparse matrices} & Random and explicit sparse matrices are independent through a constant fraction of their size. & Lemmas 5.2, 5.3 \\
\hyperref[lem-bounded-independence-lower-bounds-rs]{Reed–Solomon strings} & Serialized evaluations of random polynomials of degree \lemmatacellmath{<k} are \lemmatacellmath{k}-wise uniform. & Lemma 5.4 \\
\hyperref[thm-bounded-independence-lower-bounds-base]{Base instance} & Max-E3-LIN-2 with one fixed sparse system matrix: certifying a constant fraction of violated equations needs size \lemmatacellmath{\exp(\Omega(m))}. & Main Thm 2, Thm 6.1, Cor 6.2 \\
\hline
}
\end{center}

\subsection{Applications}

All bounds below hold for linear and for semidefinite formulations. Here \(n\) is the number of
variables and \(N\) the number of vertices, cities or elements.

\begin{center}
\lemmatatable{llll}{>{\hsize=0.753\hsize\linewidth=\hsize\raggedright\arraybackslash}X>{\hsize=0.659\hsize\linewidth=\hsize\raggedright\arraybackslash}X>{\hsize=1.647\hsize\linewidth=\hsize\raggedright\arraybackslash}X>{\hsize=0.941\hsize\linewidth=\hsize\raggedright\arraybackslash}X}{
\hline
Problem & Factor & Lower bound & Strongest earlier lower bound \\ \hline
\hyperref[thm-bounded-independence-lower-bounds-csp]{Max-E3-LIN-2}, one fixed system matrix & every factor \lemmatacellmath{<2} & \lemmatacellmath{\exp(\Omega(n))} & SDP \lemmatacellmath{\exp(\Omega(n/\log^2 n))}, scopes vary \citetext{\citealp{kothari2026exponential}} \\
\hyperref[thm-bounded-independence-lower-bounds-csp]{Max-3-SAT}, fixed scopes & every factor \lemmatacellmath{<8/7} & \lemmatacellmath{\exp(\Omega(n))} & as for Max-E3-LIN-2 \\
\hyperref[thm-bounded-independence-lower-bounds-stable]{Stable set}, one bounded-degree graph, zero-one weights & every fixed factor & \lemmatacellmath{\exp(\Omega(N))}, explicit graphs & LP \lemmatacellmath{N^{\Omega(\log N/\log\log N)}} \citetext{\citealp{bazzi2019small}} \\
\hyperref[thm-bounded-independence-lower-bounds-stable]{Stable-set and knapsack polytopes} & exact & \lemmatacellmath{\exp(\Omega(N))}, explicit; the Sparse Graph Conjecture \citetext{\citealp{braun2016average}} & LP \lemmatacellmath{2^{\Omega(N/\log N)}} \citetext{\citealp{goos2018extension}} \\
\hyperref[thm-bounded-independence-lower-bounds-csp]{Vertex cover}, one bounded-degree graph & every factor \lemmatacellmath{<7/6} & \lemmatacellmath{\exp(\Omega(N))} & LP \lemmatacellmath{N^{\Omega(\log N/\log\log N)}} \citetext{\citealp{bazzi2019small}} \\
\hyperref[thm-bounded-independence-lower-bounds-tsp]{Symmetric \lemmatacellmath{(1,2)}-TSP} & \lemmatacellmath{1.0088} & \lemmatacellmath{\exp(\Omega(N))} & none above factor one \\
\hyperref[thm-bounded-independence-lower-bounds-tsp]{Graphic TSP}, subcubic and cubic & \lemmatacellmath{1.00588} and \lemmatacellmath{1.00353} & \lemmatacellmath{\exp(\Omega(N))} & none above factor one \\
\hyperref[thm-bounded-independence-lower-bounds-matroids]{Matroids} with a polynomial-time oracle & maximization \lemmatacellmath{<2}; minimization, every factor; exact & \lemmatacellmath{\exp(\Omega(N/((\log N)^{5/2}(\log\log N)^3)))}, explicit & existence by counting \citetext{\citealp{rothvoss2013some}} \\
\hline
}
\end{center}

For TSP these are, to our knowledge, the first lower bounds for approximate formulations. On
the side of upper bounds, the subtour elimination relaxation has polynomial size and integrality
gap at most \(3/2-10^{-7}\) for metric TSP \citetext{\citealp{gupta2026recursive}} and at most \(89/64\) on graphic
instances \citetext{\citealp{gupta2026approximating}}.

\subsection{Gap amplification}

\begin{center}
\lemmatatable{lll}{>{\hsize=0.702\hsize\linewidth=\hsize\raggedright\arraybackslash}X>{\hsize=1.298\hsize\linewidth=\hsize\raggedright\arraybackslash}Xl}{
\hline
Result & What it says & Companion paper \\ \hline
\hyperref[thm-bounded-independence-lower-bounds-pcpp]{Proofs of proximity} & Every language with a polynomial-size existential circuit has a proof of proximity whose tests read one input bit and six proof bits. & Thm 2.1 \\
\hyperref[lem-bounded-independence-lower-bounds-pullback]{Exact pullback} & A slack identity with a nonnegative remainder of rank \lemmatacellmath{r} turns a formulation of the target into one of the source with \lemmatacellmath{r} more inequalities. & Lemma 3.1 \\
\hyperref[thm-bounded-independence-lower-bounds-amplification]{Gap amplification} & A shrinking gap \lemmatacellmath{\delta} to a common language becomes a constant gap on unweighted equations, with an exact slack identity and a polynomial remainder. & Thm 4.1 \\
\hyperref[cor-bounded-independence-lower-bounds-shrinking]{Shrinking gaps} & Fixed hosts of unweighted quadratic checks with a constant gap need linear and semidefinite formulations of size \lemmatacellmath{\exp(\Omega(m^{41/44}))}. & Cor 5.2 \\
\hyperref[thm-bounded-independence-lower-bounds-amplified-tsp]{Metric TSP via amplification} & A constant factor \lemmatacellmath{\alpha_0>1} needs size \lemmatacellmath{\exp(N^{\Omega(1)})}. This is weaker than the \hyperref[thm-bounded-independence-lower-bounds-tsp]{direct result}, factor \lemmatacellmath{1.0088} with size \lemmatacellmath{\exp(\Omega(N))}, but it is a nice application of gap amplification. & Thm 9.1 \\
\hyperref[thm-bounded-independence-lower-bounds-targets]{Further targets} & Independent set, clique, vertex cover, set cover, hitting set and Max-3-SAT at constant factors. These bounds are weaker than the direct ones, since gap amplification weakens the size lower bounds, but they are cleaner: they follow directly from gap amplification, as an alternative approach. & Thm 10.1 \\
\hyperref[thm-bounded-independence-lower-bounds-characterization]{Characterization} & Exactly the matrices with an affine feature representation admit a strong local gap reduction. & Thm 6.2 \\
\hyperref[prop-bounded-independence-lower-bounds-precision]{Precision profiles} & Every strong local gap reduction gives one-sided approximations of the slack with nonnegative rank \lemmatacellmath{n^{O(1+\log(1/\varepsilon))}}, polynomial in \lemmatacellmath{1/\varepsilon} on fixed lists. & Props 7.1, 7.2 \\
\hyperref[thm-bounded-independence-lower-bounds-profile]{Limits of approximation} & The converse fails: matrices with small approximate nonnegative rank, at fixed relative accuracy or along a whole precision profile, can still admit no strong local gap reduction, by an information obstruction. & Lemma 7.3, Thms 7.4, 7.5 \\
\hyperref[thm-bounded-independence-lower-bounds-mixtures]{Block mixtures} & Mixtures of clipped normalized distances on several blocks of a verifiable language reduce to constant-gap unweighted quadratic costs. & Thm 8.1 \\
\hline
}
\end{center}

\section{Key ideas}

\textbf{Selecting a submatrix.} A formulation of size \(q\) gives a factorization of size \(q+1\) of
every matrix obtained from its slack matrix by selecting sound instances and solutions, scaling
rows by nonnegative factors and adding nonnegative constants to rows. We therefore choose a
submatrix: one sound instance per row string and one \emph{selected solution} per column string. In
the polyhedral language of \citet{braun2015approximation}, this is the passage to a smaller pair of an
inner and an outer set.

\textbf{Local versus global.} The running example is the shifted Hamming matrix
\(M_{xy}=\operatorname{ham}(u_x,v_y)/m-\eta\). Without the shift its nonnegative rank is at most
\(2m\). Column \(y\) is the restriction to the row strings of the degree-one polynomial
\(z\mapsto\operatorname{ham}(z,v_y)/m-\eta\), which is negative at \(z=v_y\), a point that the rows
do not see. If the row strings and the column strings look random on every set of \(2d\)
coordinates, no small factorization can reproduce this.

\textbf{A separating matrix.} We pair \(M\) with the noise kernel truncated at degree \(d\),
\(\mathcal K(x,y)=\sum_{|S|\le d}\rho^{2|S|}\chi_S(\phi(x))\chi_S(\psi(y))\). Bounded
independence turns the average of \(\mathcal K M\) into the average noisy value of the columns at
their own strings, which is negative; for every matrix of small rank the same average is only
slightly negative. For nonnegative rank this is the hyperplane separation bound of
\citet{rothvoss2013matching}, proved here without rectangles, and the same proof bounds the positive
semidefinite rank.

\textbf{Positivity after noise.} The proof needs that a factor, smoothed by noise, stays close to a
positive semidefinite polynomial of low degree. Truncation destroys positivity; the
approximation theorem restores it at the price of an error that is still exponentially small in
\(d\), building on \citet{kothari2026exponential}.

\textbf{Gap amplification.} The companion paper turns a gap that shrinks with the instance size into
a constant gap, while preserving exact slack identities, so that lower bounds transfer to
formulations. Proofs of proximity \citetext{\citealp{bensasson2006robust}; \citealp{dinur2007pcp}} make a common language
enforceable by local tests, which keeps the input bits available for a separate price
comparison.

\section{Reading guide}

\begin{itemize}
\item \hyperref[lemmata-page-method]{The technique}: formulations, the rank lower bound, the approximation theorem,
selected solutions and products of cones.
\item \hyperref[lemmata-page-base-instance]{Sources and the base instance}: bounded independence from sparse linear
maps and from polynomial interpolation, and Max-E3-LIN-2 with a fixed system matrix.
\item \hyperref[lemmata-page-applications]{Applications}: constraint satisfaction, stable set, TSP and matroids.
\item \hyperref[lemmata-page-amplification]{Gap amplification}: proofs of proximity, the amplifier and its
applications, the characterization of gap reductions and its limits, and block mixtures.
\end{itemize}

The formal proofs for expander families and the zig-zag product reuse 44 modules adapted from
the OpenAI mathematics repository through a Lean port of the hardness of Max-3-SAT. The
\href{https://github.com/ZIB-IOL/lemmata/blob/71b3684cbf67712fa6fd1c6bfa87f85bc6df1d50/docs/bounded-independence-lower-bounds/NOTICE.txt}{attribution notice} records the source revisions, and these modules retain their
\href{https://github.com/ZIB-IOL/lemmata/blob/71b3684cbf67712fa6fd1c6bfa87f85bc6df1d50/docs/bounded-independence-lower-bounds/LICENSE-APACHE.txt}{Apache license}.

\section{The technique}\label{lemmata-page-method}

This page states the general results: the model of formulations, the rank lower bound with its
separating matrix and approximation theorem, the passage to formulations through selected
solutions, and the extension to products of cones. All results hold for linear and for
semidefinite formulations alike.

\subsection{Formulations and slack matrices}

An optimization problem consists of instances \(f\), feasible solutions \(w\), real values
\(\operatorname{val}_f(w)\) and a sign \(\tau\), with \(\tau=1\) for maximization and \(\tau=-1\) for
minimization. What a formulation must certify is described by two real functions of the
instance, a \emph{completeness guarantee} \(C\) and a \emph{soundness guarantee} \(S\) with \(\tau C\ge\tau S\)
\citetext{\citealp{braun2015approximation}; \citealp{braun2019affine}}. An instance is \emph{sound}
\href{https://lemmata.iol.berlin/extended-formulations-core\#def-extended-formulations-core-sound-instance}{Instances that satisfy the soundness guarantee} if \(\tau\operatorname{val}_f(w)\le\tau S(f)\)
for all \(w\).

A \emph{formulation with guarantees \((C,S)\)} fixes a feasible region \(P\), a point \(p_w\in P\) for every
solution \(w\), and an affine function \(L_f\) for every sound instance \(f\), such that

\begin{equation}
\label{eq-bounded-independence-lower-bounds-formulation}
\lemmatafit[\dimexpr\linewidth-4em\relax]{L_f(p_w)=\operatorname{val}_f(w)\quad\text{for all }w,\qquad
\tau L_f(p)\le\tau C(f)\quad\text{for all }p\in P.}
\end{equation}

In a linear formulation \(P\) is a polyhedron with \(q\) inequalities
\href{https://lemmata.iol.berlin/extended-formulations-core\#def-extended-formulations-core-problem-lp-formulation}{LP formulation of an optimization problem}; in a semidefinite formulation \(P\) is
the set of points at which an affine map into the real symmetric matrices of order \(q\) is
positive semidefinite \href{https://lemmata.iol.berlin/extended-formulations-core\#def-extended-formulations-core-problem-sdp-formulation}{SDP formulation of an optimization problem}. The least
sizes are \(\operatorname{fc}_{\rm LP}(C,S)\) and \(\operatorname{fc}_{\rm SDP}(C,S)\)
(\href{https://lemmata.iol.berlin/extended-formulations-core\#def-extended-formulations-core-fc-lp}{LP formulation complexity}, \href{https://lemmata.iol.berlin/extended-formulations-core\#def-extended-formulations-core-fc-sdp}{SDP formulation complexity}). The
points do not depend on the instance and the values at the points are exact; only the guarantee
over all of \(P\) is approximate.

A formulation within factor \(\alpha\ge1\) of a maximization problem, with \(L_f\le\alpha\operatorname{OPT}_f\) on
\(P\), has the guarantees \((C,S)\) whenever \(C\ge\alpha S\); for minimization, \(L_f\ge\operatorname{OPT}_f/\alpha\)
gives the guarantees whenever \(C\le S/\alpha\). At factor one, \(C=S=\operatorname{OPT}\), these are exact
formulations, as in the classical theory of extended formulations. For constraint satisfaction
problems, \((c,s)\) stands for \(C(f)=c|f|\) and \(S(f)=s|f|\), where \(|f|\) is the number of
constraints.

The \emph{slack matrix} \href{https://lemmata.iol.berlin/extended-formulations-core\#def-extended-formulations-core-problem-slack}{Slack matrix of an optimization problem} has rows indexed by the sound
instances, columns indexed by the solutions and entries \(\tau(C(f)-\operatorname{val}_f(w))\).

\begin{theorem}[{{Factorization theorem}}]\label{thm-bounded-independence-lower-bounds-factorization}
(\citetext{\citealp{braun2019affine}}, Theorem 2.4) Let \(f_x\) be sound instances and \(w_y\) solutions, and let \(M\) be
a matrix with
\[
\lemmatafit{M_{xy}=\lambda_x\,\tau\big(C(f_x)-\operatorname{val}_{f_x}(w_y)\big)+\mu_x,\qquad \lambda_x,\mu_x\ge0.}
\]
Then \(\operatorname{rank}_+M\le\operatorname{fc}_{\rm LP}(C,S)+1\) and
\(\operatorname{rank}_{\rm psd}M\le\operatorname{fc}_{\rm SDP}(C,S)+1\).
\end{theorem}

In other words, lower bounds on the ranks of a \emph{submatrix} of the slack matrix, with rows scaled
and shifted, are lower bounds for every formulation. Selecting solutions shrinks the inner set
and selecting sound instances enlarges the outer set of the polyhedral pair of
\citet{braun2015approximation}.

\subsection{The rank lower bound}

Let \(x\in X\) and \(y\in Y\) be independent and uniform on finite sets. Maps \(\phi:X\to\{-1,1\}^m\)
and \(\psi:Y\to\{-1,1\}^m\), the \emph{row encoding} and the \emph{column encoding}, turn them into random
strings, the row strings \(\phi(x)\) and the column strings \(\psi(y)\); a string may occur with any
multiplicity. A random string is \emph{\(t\)-wise uniform} if its restriction to every set of at most
\(t\) coordinates is uniform. The \emph{noise operator} \(T_\rho\), for \(0<\rho<1\), averages a function
over independent flips of each coordinate with probability \((1-\rho)/2\); on characters,
\(T_\rho\chi_S=\rho^{|S|}\chi_S\).

\begin{theorem}[{{Rank lower bound}}]\label{thm-bounded-independence-lower-bounds}
(Main Theorem 1, Theorem 3.1) There are absolute constants \(c_1,c_2>0\) with the following
property. Let the row strings \(\phi(x)\) and the column strings \(\psi(y)\) both be \(2d\)-wise
uniform. Let \(M_{xy}=F_y(\phi(x))\le1\), where each \(F_y\) is a polynomial on \(\{-1,1\}^m\) of
degree at most \(d\). If \(\mathbb E_y(T_{\rho^2}F_y)(\psi(y))\le-\delta\) for some \(0<\rho<1\) and
\(\delta>0\), then
\[
\lemmatafit{\delta\exp\{c_1d(1-\rho)^{3/2}\}\le c_2\operatorname{rank}_+M
\quad\text{and}\quad
\delta\exp\{c_1d(1-\rho)^{3/2}\}\le c_2(\operatorname{rank}_{\rm psd}M)^2.}
\]
\end{theorem}

A matrix of finite nonnegative or positive semidefinite rank has nonnegative entries, so the
entries lie in \([0,1]\) whenever a bound is claimed. Column \(y\) of \(M\) is the restriction of \(F_y\)
to the row strings; outside them \(F_y\) may take any values, and the negative value is required at the column's own string, which need not be a row
string, after noise, and only on average over \(y\). The polynomials are typically sums of
\(k\)-juntas, and the negative value usually comes from a shift; the crucial hypothesis is the
bounded independence of both families of strings. Bounded independence alone does not suffice:
without the shift, the matrices below have small nonnegative rank.

\textbf{The separation.} The proof exhibits one matrix built from the two encodings, the noise kernel
truncated at degree \(d\),
\[
\lemmatafit{\mathcal K(x,y)=\sum_{|S|\le d}\rho^{2|S|}\chi_S(\phi(x))\chi_S(\psi(y)),}
\]
and shows, with \(\varepsilon=\exp\{-c_1d(1-\rho)^{3/2}\}\), that

\begin{equation}
\label{eq-bounded-independence-lower-bounds-separation}
\lemmatafit[\dimexpr\linewidth-4em\relax]{-c_2\,\varepsilon\min\{\operatorname{rank}_+M,(\operatorname{rank}_{\rm psd}M)^2\}
\;\le\;\mathbb E_{x,y}\mathcal K(x,y)M_{xy}\;=\;\mathbb E_y(T_{\rho^2}F_y)(\psi(y))\;\le\;-\delta.}
\end{equation}

The identity uses only the uniformity of the row strings: by bounded independence, the
characters of degree at most \(d\) are orthonormal under the distribution of \(\phi(x)\). The first
inequality holds for every matrix with entries in \([0,1]\): the separating matrix sees a factor
only through its degree-\(d\) projection, which by bounded independence pairs with polynomials of
degree at most \(d\) as if the row strings were the whole cube. For nonnegative rank the first
inequality is the hyperplane separation bound of \citet{rothvoss2013matching} with \(W=-\mathcal K\),
proved here from the positivity of the factors rather than from rectangles; for positive
semidefinite rank there are no rectangles, and the same proof applies.

\begin{theorem}[{{Approximation by positive semidefinite polynomials}}]\label{thm-bounded-independence-lower-bounds-approximation}
(Theorem 3.4) There are absolute constants \(c_1,c_2>0\) with the following property. Let
\(Q:\{-1,1\}^m\to\mathbb S^r_+\), \(0<\rho<1\) and \(d\ge1\). There is a matrix-valued polynomial
\(P\) of degree at most \(d\) whose values at all points of the cube are positive semidefinite, with
\[
\lemmatafit{\|T_\rho Q-P\|_{2,\mathrm F}\le c_2\,r\exp\{-c_1d(1-\rho)^{3/2}\}\,\|Q\|_{2,\mathrm{op}}.}
\]
\end{theorem}

Truncating the expansion of \(T_\rho Q\) at degree \(d\) would give a small error, but the truncation
need not be positive semidefinite. The theorem keeps positivity at every point of the cube; its
proof builds on the decomposition and correction of \citet{kothari2026exponential}, with explicit
dependence on the noise as it tends to zero. The case \(r=1\) is all that nonnegative rank and
linear formulations need.

\begin{example}[{{The running example}}]\label{ex-bounded-independence-lower-bounds-hamming}
For strings \(u_x,v_y\in\{-1,1\}^m\) and \(0<\eta\le1\), the \emph{shifted Hamming matrix} is
\(M_{xy}=\operatorname{ham}(u_x,v_y)/m-\eta\). Without the shift its nonnegative rank is at most
\(2m\), and its ordinary rank is at most \(m+1\) for every \(\eta\). With
\(F_y(z)=\tfrac12-\eta-\langle z,v_y\rangle/(2m)\), a polynomial of degree one, the noisy value at
the column's own string is \((T_{\rho^2}F_y)(v_y)=\tfrac12-\eta-\rho^2/2\), which for
\(\rho=1-\eta/2\) equals \(-\eta/2-\eta^2/8\).
\end{example}

\begin{corollary}[{{Shifted Hamming matrices}}]\label{cor-bounded-independence-lower-bounds-hamming}
(Corollary 3.6) There are absolute constants \(c_1,c_2>0\) such that, if the strings \(u_x\) and \(v_y\)
are \(2d\)-wise uniform, \(d\ge1\) and \(0<\eta\le1\), the shifted Hamming matrix \(M\) satisfies
\[
\lemmatafit{\eta\exp(c_1d\,\eta^{3/2})\le c_2\operatorname{rank}_+M
\quad\text{and}\quad
\eta\exp(c_1d\,\eta^{3/2})\le c_2(\operatorname{rank}_{\rm psd}M)^2.}
\]
\end{corollary}

The polynomials have degree one; the large parameter \(d\) comes from the independence of the two
families of strings, not from the degree needed to express the polynomials.

\subsection{Selected solutions}

In applications the slack of an arbitrary solution may depend on the instance in a complicated
way. The rank lower bound needs its hypothesis only for one \emph{selected solution} \(w_y\) per column
string. A column string need not specify an instance on which a guarantee is required: all that
matters is that \(w_y\) is feasible, so that it has a point in the formulation, independent of the
instance. If its slack is a sum of \(k\)-juntas of the instance's string, noise changes it only
slightly.

\begin{theorem}[{{Lower bound from selected solutions}}]\label{thm-bounded-independence-lower-bounds-selected}
(Theorem 4.2) Let \(\phi(x)\) and \(\psi(y)\) be \(2d\)-wise uniform. Suppose that for every \(x\) there
are a sound instance \(f_x\) and numbers \(\lambda_x,\mu_x\ge0\), and for every \(y\) a solution \(w_y\),
such that
\[
\lemmatafit{\lambda_x\,\tau\big(C(f_x)-\operatorname{val}_{f_x}(w_y)\big)+\mu_x=F_y(\phi(x))\le1,\qquad
F_y=a_y+\sum_jh_{yj},\qquad\sum_j\operatorname{osc}(h_{yj})\le1,}
\]
where \(a_y\) is a constant and each \(h_{yj}\) is a \(k\)-junta, \(1\le k\le d\). If
\(\mathbb E_yF_y(\psi(y))\le-\delta\) for some \(0<\delta\le1\), then for absolute constants
\(c_1,c_2>0\)
\[
\lemmatafit{\delta\exp\big(c_1d(\delta/k)^{3/2}\big)\le c_2\big(\operatorname{fc}_{\rm LP}(C,S)+1\big)
\quad\text{and}\quad
\delta\exp\big(c_1d(\delta/k)^{3/2}\big)\le c_2\big(\operatorname{fc}_{\rm SDP}(C,S)+1\big)^2.}
\]
\end{theorem}

Every application provides three things: encodings with bounded independence, from one of the
\hyperref[lemmata-page-base-instance]{sources}; a proof that the instances given by the row strings are sound; and
selected solutions that beat the guarantee on their own instances, with slacks that are sums of
\(k\)-juntas on all instances.

\subsection{Products of cones}

\begin{corollary}[{{Products of semidefinite cones}}]\label{cor-bounded-independence-lower-bounds-blocks}
(Corollary 4.4) Under the hypotheses of \autoref{thm-bounded-independence-lower-bounds-selected}, every
semidefinite formulation with guarantees \((C,S)\) whose affine map takes values in block-diagonal
matrices with diagonal blocks of orders \(r_1,\ldots,r_t\) satisfies
\[
\lemmatafit{\delta\exp\big(c_1d(\delta/k)^{3/2}\big)\le c_2\Big(1+\sum_{i=1}^tr_i^2\Big).}
\]
\end{corollary}

Linear programs are the case of blocks of order one. A Lorentz cone
\(\{(x,z)\in\mathbb R^n\times\mathbb R:\|x\|\le z\}\) is the projection of the set of all \((x,z,a)\)
with \(\sum_ia_i\le z\) and the \(2\times2\) matrices with rows \((a_i,x_i)\) and \((x_i,z)\) positive
semidefinite. So a formulation with \(q\) linear inequalities and Lorentz cones of total dimension
\(D\) obeys the bound with \(1+q+4D\): all lower bounds of this entry hold for second-order cone
formulations as well. For blocks of a fixed order, exponential bounds for the cut polytope are
due to \citet{fawzi2013exponential}.

\subsection{Relation to symmetric lower bounds}

The proof follows the pattern of the orbit criterion for symmetric extended formulations
\citetext{\citealp{braun2012algebraic}}, as in the lower bound for the spanning tree polytope of
\citet{pokutta2026approximate} (\href{https://lemmata.iol.berlin/spanning-tree-symmetric-ef\#cor-spanning-tree-symmetric-ef-exact-lp}{Exact LP lower bound}). There, small orbits make
the slack of each inequality constant on orbits, a signed combination of trees that is
nonnegative on every orbit lies in the polytope, and an explicit one violates a triangle
inequality. Here the separating matrix takes the place of the signed combination, the degree-\(d\)
projections of the factors take the place of the orbit sums, bounded independence takes the
place of the small orbits, and the negative noisy values take the place of the violated
inequality. No symmetry is assumed; the approximation theorem replaces exact invariance, and the
error is paid once per factor, which yields a bound on the rank instead of a contradiction.

\subsection{Limits: perfect matching}

The technique does not give the exponential lower bounds for perfect matching
\citetext{\citealp{rothvoss2013matching}; \citealp{braun2015matching}; \citealp{openai2026shifted}}. In the natural encoding the
column of a matching is a sum of \(N/2\) two-juntas whose minimum is one unit below its average
scale, so the margin is \(\delta\le2/N\) and the exponent \(d(\delta/k)^{3/2}\) is \(O(N^{-1/2})\).
This is not only a matter of encoding: maximum-weight matching with nonnegative weights has
formulations within factor \(1+\varepsilon\) with \(N^{O(1/\varepsilon)}\) inequalities
\citetext{\citealp{braun2015matching}}, so exponential lower bounds hold only at gaps of order \(1/N\), where the
bounds here degrade.

\section{Sources of bounded independence and the base instance}\label{lemmata-page-base-instance}

The \hyperref[thm-bounded-independence-lower-bounds]{rank lower bound} needs two encodings whose strings
are \(2d\)-wise uniform, with \(d\) as large as possible, ideally proportional to the length \(m\) of
the strings. For lower bounds on formulations the encodings must, in addition, fit the problem:
the row strings must define sound instances, and the column strings must admit selected
solutions with small slack. We call the constructions \emph{sources}: they provide the bounded
independence from which the hardness arises.

\subsection{Sparse linear maps}

We identify a bit \(b\in\mathbb F_2\) with the sign \((-1)^b\). A binary matrix \(A\) with \(m\) rows is
\emph{independent through \(t\)} if no nonempty set of at most \(t\) rows sums to zero.

\begin{lemma}[{{Linear maps}}]\label{lem-bounded-independence-lower-bounds-linear}
(Lemma 5.1) If \(A\) is independent through \(t\), then for uniform \(y\) the string \(Ay\) is \(t\)-wise
uniform, and so is every translate \(b+Ay\) by a fixed \(b\).
\end{lemma}

Conversely, a dependence among at most \(t\) rows would make the corresponding parity of \(Ay\)
constant. A row with exactly three ones is the left-hand side of an equation in exactly three
variables, an equation of Max-E3-LIN-2.

\begin{lemma}[{{Regular triples}}]\label{lem-bounded-independence-lower-bounds-regular}
(Lemma 5.2) Let \(L,n\) be positive integers and \(d\ge0\) with \(1024L^2d\le n\). There is an
\(Ln\times3n\) binary matrix that is independent through \(2d\), has three parts of \(n\) variables,
one variable from each part in every row, and each variable in exactly \(L\) rows. One may
prescribe \(L\) layers of \(n\) rows each and require that every variable occur once in each layer.
\end{lemma}

The layers are used for the tours of the \hyperref[lemmata-page-applications]{applications}.

\begin{lemma}[{{Explicit sparse matrices}}]\label{lem-bounded-independence-lower-bounds-explicit}
(Lemma 5.3) For every fixed integer \(k\ge1\) there are constants \(c>0\), \(g\ge2\) and \(D_1\) and, for
every \(i\ge0\), binary matrices \(A_i\) with \(m_i\) rows and \(m_i/k\) columns, \(g^i\le m_i\le
D_1g^i\), with exactly six ones in every row and exactly \(6k\) ones in every column, which are independent
through \(2\lfloor cm_i\rfloor\). Their rows come with a fixed partition into blocks of \(k\).
\end{lemma}

The explicit matrices are transposes of parity-check matrices of expander codes, by the method
of \citet{sipser1996expander} and \citet{zemor2001expander}. The paper also shows that \(A_i\) can be computed in
time polynomial in \(m_i\).

\subsection{Polynomial interpolation}

\begin{lemma}[{{Reed–Solomon strings}}]\label{lem-bounded-independence-lower-bounds-rs}
(Lemma 5.4) Let \(\mathbb F_{2^h}\) be a finite field with distinct nodes \(v_1,\ldots,v_K\), let
\(\operatorname{bin}:\mathbb F_{2^h}\to\{0,1\}^h\) be a bijection, and let \(b=(b_1,\ldots,b_K)\) be
a fixed word. If \(P\) is a uniformly random polynomial of degree less than \(k\), then the binary
string \((\operatorname{bin}(P(v_i)+b_i))_{i=1}^K\) of length \(Kh\) is \(k\)-wise uniform.
\end{lemma}

\subsection{The base instance: Max-E3-LIN-2 with a fixed system matrix}

An instance of Max-E3-LIN-2 with system matrix \(A\), three ones per row, is a right-hand side
\(b\in\mathbb F_2^m\); an assignment \(y\) violates \(\operatorname{wt}(b+Ay)=\operatorname{ham}(b,Ay)\)
equations. We keep \(A\) fixed and let only \(b\) vary. On a translate of the image of \(A\) that is
far from the image itself, the slack matrix for certifying many violated equations is the
\hyperref[cor-bounded-independence-lower-bounds-hamming]{shifted Hamming matrix} with \(u_x=b_x\) and
\(v_y=Ay\).

\begin{theorem}[{{Max-E3-LIN-2 with a fixed system matrix}}]\label{thm-bounded-independence-lower-bounds-base}
(Theorem 6.1) Let \(0<\Delta<1/2\) and let \(L\) be an integer with \(L(1/2-\Delta)^2>3\). For every
\(n\ge1024L^2\) there are an \(Ln\times3n\) matrix \(A\) as in
\autoref{lem-bounded-independence-lower-bounds-regular}, with distinct rows and independent through
\(2d\) for some \(d\ge n/(2048L^2)\), and a set \(D\) of more than \(\Delta m\) rows, \(m=Ln\), such that
for every \(T\subseteq D\)
\[
\lemmatafit{\min_y\operatorname{wt}(\mathbf 1_T+Ay)=|T|.}
\]
For \(0<\eta\le|T|/m\) the nonnegative matrix indexed by \(x,y\in\mathbb F_2^{3n}\),
\(M_{xy}=\operatorname{wt}(\mathbf 1_T+A(x+y))/m-\eta\), satisfies
\[
\lemmatafit{\eta\exp(c_Lm\eta^{3/2})\le c_2\min\{\operatorname{rank}_+M,(\operatorname{rank}_{\rm psd}M)^2\}}
\]
for some \(c_L>0\), depending only on \(L\), and an absolute constant \(c_2>0\).
\end{theorem}

\begin{corollary}[{{Fixed and vanishing fractions}}]\label{cor-bounded-independence-lower-bounds-linked}
(Main Theorem 2, Corollary 6.2) For every \(0<\Delta<1/2\) there is a sequence of system matrices
\(A\) and sets \(D\) as above such that, for linear and semidefinite formulations of the minimum
number of violated equations on the right-hand sides \(\mathbf 1_T+Ax\):

\begin{enumerate}
\item for \(T=D\), certifying any fixed fraction \(0<\eta\le\Delta\) of violated equations requires
size \(\exp(\Omega(m))\);
\item for fixed \(0<a<2/3\) and \(0<\theta\le1\) and all large \(m\) there is \(T\subseteq D\) of size
\(\lfloor m^{1-a}\rfloor\) for which certifying the vanishing fraction \(\eta=\theta|T|/m\)
requires size \(\exp(\Omega(m^{1-3a/2}))\).
\end{enumerate}
\end{corollary}

For \(\Delta=\frac12-\varepsilon\) and \(\eta=\varepsilon\), this is the extended formulation
counterpart of the optimal inapproximability theorem of \citet{hastad2001some} for Max-E3-LIN-2:
every instance has at most a fraction \(\frac12+\varepsilon\) of satisfiable equations, while
certifying that at most a fraction \(1-\varepsilon\) can be satisfied requires exponential size.
The statement is unconditional, but it concerns formulations rather than all algorithms, and it
holds for instances with one fixed system matrix. The analogous statement for the
sum-of-squares hierarchy, for random instances, is due to \citet{grigoriev2001linear} and
\citet{schoenebeck2008linear}. Part 2, where the gap tends to zero while the bound stays strongly
exponential, is the input of the \hyperref[lemmata-page-amplification]{gap amplification}.

The exponential ranks need exact factorizations: for \(\eta=\Delta/2\) the same matrices have
multiplicative \((1+\varepsilon)\)-approximations of polynomial nonnegative rank (Proposition 6.3).

\section{Applications}\label{lemmata-page-applications}

Every application follows the \hyperref[thm-bounded-independence-lower-bounds-selected]{pattern of selected solutions}.
We encode instances by row strings and selected solutions by column strings taken from one of
the \hyperref[lemmata-page-base-instance]{sources}. We show that every solution has a large objective value on the
instances given by the row strings, so that these instances are sound for the guarantees we
test. And we choose, for every column string, one solution with a small objective value on its
own instance whose slack on all instances is a sum of \(k\)-juntas of the instance's string.

\begin{center}
\lemmatatable{llll}{>{\hsize=0.639\hsize\linewidth=\hsize\raggedright\arraybackslash}X>{\hsize=0.639\hsize\linewidth=\hsize\raggedright\arraybackslash}X>{\hsize=1.721\hsize\linewidth=\hsize\raggedright\arraybackslash}Xl}{
\hline
Application & Row and column strings & Normalized slack \lemmatacellmath{F_y(z)} of the selected solution & Juntas \\ \hline
Constraint satisfaction & \lemmatacellmath{\mathbf 1_D+Ax} and \lemmatacellmath{Ay} & \lemmatacellmath{\operatorname{ham}(z,Ay)/m-\eta}, the running example & \lemmatacellmath{k=1} \\
Stable set at every factor & \lemmatacellmath{u+Ax} and \lemmatacellmath{Ay}, blocks of \lemmatacellmath{k} equations & \lemmatacellmath{\frac12-\frac1b\#\{\text{blocks }J\text{ with }z_J=(Ay)_J\}} & block size \lemmatacellmath{k} \\
Metric and graphic TSP & \lemmatacellmath{b_0+Ax} and \lemmatacellmath{Ay}, layered & cost of the selected tour on the metric \lemmatacellmath{D_z}, shifted and scaled & constant \\
Matroids & serialized Reed–Solomon codewords & average inner-code distance of the symbols, minus \lemmatacellmath{\eta} & \lemmatacellmath{h} bits \\
\hline
}
\end{center}

\subsection{Constraint satisfaction}

The constraint satisfaction problems are a direct application of the
\hyperref[thm-bounded-independence-lower-bounds-base]{base instance}: their slack matrices are positive
multiples of its shifted Hamming matrix.

\begin{theorem}[{{Constraint satisfaction on one fixed system matrix}}]\label{thm-bounded-independence-lower-bounds-csp}
(Main Theorem 3, Appendix A) For all guarantees and factors in the stated ranges there are
\(\kappa,L>0\) and, for all sufficiently large \(n\), one system matrix \(A\) with \(Ln\) equations on
\(3n\) variables such that the following problems require linear and semidefinite formulations of
size at least \(\exp(\kappa n)\).

\begin{enumerate}
\item Max-E3-LIN-2 with system matrix \(A\), the right-hand sides varying, with guarantees \((c,s)\) for
all \(\frac12<s\le c<1\); hence at every factor \(1\le\alpha<2\).
\item Max-3-SAT with zero-one weights on the \(8Ln\) clauses that can be written on the scopes of the
equations, each with exactly three literals, with guarantees \((c,s)\) for all
\(\frac78<s\le c<1\); hence at every factor \(1\le\alpha<8/7\).
\item Maximum-weight stable set with zero-one weights on the conflict graph of the system, a fixed
graph on \(8Ln\) vertices of maximum degree at most \(8+24L\), at every factor \(1\le\alpha<2\).
\item Minimum-weight vertex cover with zero-one weights on the same graph, at every factor
\(1\le\alpha<7/6\); the same holds for set cover with sets of frequency two and for hitting all
pairs of a fixed family.
\end{enumerate}
\end{theorem}

The thresholds \(2\) and \(8/7\) are those at which \citet{kothari2026exponential} prove semidefinite lower
bounds of order \(\exp(\Omega(n/\log^2n))\) for instances whose scopes vary; they are tight, since
one linear program in the local-assignment variables reaches them on every system. With one fixed
system matrix, the reduction of \citet{feige1996interactive} gives a graph with \(8Ln\) vertices instead of
about \(n^3\), so the exponent stays linear in the number of vertices.

\subsection{Stable set and knapsack}

Grouping a constant number of equations into blocks makes the agreement of whole blocks rare.
This gives every fixed factor.

\begin{theorem}[{{Stable set at every fixed factor}}]\label{thm-bounded-independence-lower-bounds-stable}
(Main Theorem 4, Theorems B.1 and B.3) For every fixed \(\alpha\ge1\) there are \(c>0\) and \(D\) such
that for every sufficiently large \(N\) some graph on \(N\) vertices of maximum degree at most \(D\)
requires linear and semidefinite formulations of size at least \(\exp(cN)\) for maximum-weight
stable set within factor \(\alpha\), even with zero-one weights. At \(\alpha=1\), odd subdivisions of
sparse graphs prove the Sparse Graph Conjecture of \citet{braun2016average}, and there are knapsack
polytopes with \(m\) items whose linear and semidefinite extension complexities are
\(\exp(\Omega(m))\).
\end{theorem}

The graphs come from a fixed recipe built from explicit expanders; the paper shows that they,
and the knapsack instances, can be constructed deterministically in polynomial time.

The stable-set polytopes of these graphs are explicit \(0/1\)-polytopes of dimension \(N\) whose
linear and semidefinite extension complexities are \(\exp(\Omega(N))\). Most \(0/1\)-polytopes have
this property, by counting \citetext{\citealp{rothvoss2013some}; \citealp{briet2015existence}}, but to our knowledge no
explicit example was known; \citet{goos2018extension} obtained \(2^{\Omega(N/\log N)}\) for linear
formulations on explicit bounded-degree graphs.

\subsection{Metric and graphic TSP}

A metric assigns a cost to every pair of cities, and every cyclic order of the cities is feasible
for every metric. A tour constructed from an assignment may depend on the instance, and then its
point does not define a column of a slack matrix, the obstacle identified by \citet{braun2019affine}.
Selected solutions remove it: we choose one tour for every column string and evaluate it
unchanged on all metrics. Parity gadgets realize the equations of a layered system in a metric.

\begin{theorem}[{{Metric and graphic TSP}}]\label{thm-bounded-independence-lower-bounds-tsp}
(Main Theorem 5, Theorem C.1) There is \(c>0\) such that for every sufficiently large number \(N\) of
cities every linear or semidefinite formulation of size less than \(\exp(cN)\) fails to approximate
the following versions of TSP within the stated factors: symmetric \((1,2)\)-metrics in which every
city has at most four neighbors at distance one, factor \(1.0088\); shortest-path metrics of
connected graphs of maximum degree three, factor \(1.00588\); and of connected cubic graphs, factor
\(1.00353\) for even \(N\).
\end{theorem}

The graphic bounds hold also for distances truncated at two, and the graphs may be required to be
bridgeless subgraphs of one fixed graph of maximum degree four. To our knowledge these are the
first lower bounds for approximate formulations of TSP. They complement the upper bounds of the
subtour elimination relaxation, which has polynomial size and integrality gap at most
\(3/2-10^{-7}\) for metric TSP \citetext{\citealp{gupta2026recursive}} and at most \(89/64\) on graphic instances
\citetext{\citealp{gupta2026approximating}}. On the algorithmic side, \citet{buhai2026approximation} obtained a
polynomial-time \((4/3-\varepsilon)\)-approximation for graphic TSP; since the subtour relaxation
has integrality gap at least \(4/3\) on graphic instances, their analysis compares with an optimal
tour.

\subsection{Matroids}

The greedy algorithm optimizes every linear objective over a matroid with one independence query
per element. Nevertheless:

\begin{theorem}[{{Explicit matroids}}]\label{thm-bounded-independence-lower-bounds-matroids}
(Main Theorem 6, Theorem D.1) There are matroids \(M_N\) on \(N\) elements, for every sufficiently
large \(N\), with independence decided by explicit tests, such that for every fixed \(1\le\alpha<2\) every linear or semidefinite formulation of
maximum-weight bases or independent sets within factor \(\alpha\) has size
\[
\lemmatafit{\exp\Big(\Omega_\alpha\Big(\frac{N}{(\log N)^{5/2}(\log\log N)^3}\Big)\Big).}
\]
The same holds for minimum-cost bases at every fixed factor, and for exact extensions of the base
and independence polytopes. At factor two a linear program with \(2N+1\) inequalities suffices.
\end{theorem}

The paper shows that the matroids and their independence tests can be computed in deterministic
polynomial time.

The matroids are elementary split matroids \citetext{\citealp{berczi2023hypergraph}}, defined by caps on the
intersections with \emph{centers}, sets of elements that come from a Reed–Solomon code whose symbols
are written in a smaller alphabet by an inner code. The field indexes the centers; it does not
represent the matroid. For \(d\ge2\) the matroids have \(U_{2,4}\) minors, are neither binary nor
regular, are not representable over any field with at most \(d\) elements, and are not paving
(Proposition D.11). Exponential extension complexity of some matroid polytopes follows from
counting \citetext{\citealp{rothvoss2013some}}, and explicit examples have been asked for \citetext{\citealp{aprile2022extended}; \citealp{ferroni2025face}}; regular
matroids admit small extended formulations \citetext{\citealp{aprile2022regular}}.

\section{Gap amplification}\label{lemmata-page-amplification}

The \hyperref[cor-bounded-independence-lower-bounds-linked]{base instance} also gives lower bounds when
the gap shrinks: on one fixed system of equations, certifying a vanishing fraction of violated
equations still requires strongly exponential size. The companion paper
\citetext{\citealp{pelleriti2026formulation}} turns such shrinking gaps into constant gaps, in a way that preserves
formulations. A reduction between problems transfers lower bounds on formulations only if it is
\emph{exact}: the slack of the source must be expressed through the slack of the target, entry by
entry, up to a nonnegative remainder of small rank. Reductions that work instance by instance,
as in complexity theory, need not do this. The tool that makes exact reductions possible here is
the proof of proximity.

\subsection{Proofs of proximity}

A verifier of membership in a language might check a witness for \emph{some} valid word rather than
the word one intends to price. A proof of proximity takes the supplied word as a second oracle
and must reject every proof at a rate proportional to the distance of the word from the language
\citetext{\citealp{bensasson2006robust}; \citealp{dinur2007pcp}}. This makes the language a constraint that can be enforced
by local tests, while its input bits remain accessible to a separate price comparison.

\begin{theorem}[{{Proximity input}}]\label{thm-bounded-independence-lower-bounds-pcpp}
(Theorem 2.1 of the companion paper) There are absolute \(t\) and \(\sigma>0\) with the
following property. Let \(W\subseteq\{0,1\}^M\), \(M\ge1\), be described by a circuit with \(w\)
existential witness bits and \(k\) gates. There is a list of \(R\ge1\) equiprobable nonadaptive tests
on an input \(z\) and \(p\) proof bits, with \(p+R\le(M+w+k+1)^t\), each reading one input bit and six
proof bits. Every \(z\in W\) has a perfectly accepting proof, and for every
\(z,\pi\) and every \(\delta\le1\) with \(\operatorname{ham}(z,z')\ge\delta M\) for all \(z'\in W\), the
failure fraction is at least \(\sigma\delta\).
\end{theorem}

The tester is nonuniform: we need its existence and polynomial size, not optimal proof length.

\subsection{Exact reductions}

For minimization put \(S_{xy}=f_x(y)-c_x\), the slack of solution \(y\) on instance \(x\) at the
certificate \(c_x\). A formulation assigns a nonnegative affine function to each row, taking
exactly the values \(S_{xy}\) at the points of the solutions.

\begin{lemma}[{{Exact pullback}}]\label{lem-bounded-independence-lower-bounds-pullback}
(Lemma 3.1 of the companion paper) Suppose \(a,b>0\) and
\[
\lemmatafit{aS_{xy}=bT_{x,E(y)}+\sum_{j=1}^rA_j(x)B_j(y),\qquad A_j,B_j\ge0.}
\]
Then any formulation of \(T\) with \(s\) inequalities gives one of \(S\) with \(s+r\) inequalities. More
generally, if \(S=P\circ T(E)+R\), with \(\circ\) the entrywise product, then
\(\operatorname{rank}_+S\le\operatorname{rank}_+P\operatorname{rank}_+T+\operatorname{rank}_+R\) and
\(\operatorname{rank}_{\rm psd}S\le\operatorname{rank}_{\rm psd}P\operatorname{rank}_{\rm psd}T+\operatorname{rank}_{\rm psd}R\).
\end{lemma}

\subsection{The amplifier}

\begin{theorem}[{{Formulation-preserving gap amplification}}]\label{thm-bounded-independence-lower-bounds-amplification}
(Theorem 4.1 of the companion paper) Fix \(0<\rho<1\). There are constants \(0<u<v<1\),
depending only on \(\rho\), with the following property. Let \(m\ge1\) and \(1\le\delta m\le m\). For
every row let \(u_x\in\{0,1\}^m\), and let the solution words \(v(y)\) belong to a common language
\(W\subseteq\{0,1\}^m\) given by an existential circuit with \(w\) witness bits and \(G\) gates,
\(w+G\le(m+1)^s\) for a fixed \(s\), such that \(\operatorname{ham}(u_x,z)\ge\delta m\) for all \(x\) and
all \(z\in W\). Put \(f_x(y)=\operatorname{ham}(u_x,v(y))/m\). There are an unweighted system of
quadratic equations, of size polynomial in \(m\) for fixed \(s\), over \(\mathbb F_2\) with at most three addresses each and a common encoding \(E\) such
that the failure fraction \(F_x\) satisfies
\[
\lemmatafit{F_x(w)\ge v\quad\text{for all }x,w,\qquad
\lambda(f_x(y)-\rho\delta)=b\big(F_x(E(y))-u\big)+R_{xy},}
\]
where \(\lambda,b>0\), \(\lambda\rho\delta=bu\), \(R\ge0\) and \(\operatorname{rank}_+R=O_\rho(m^2\log(m+1))\).
Only answers to unary equations vary with the row. The same system, encoding and remainder work
with \(\rho\delta\) and \(u\) multiplied by any common factor \(0<a\le1\).
\end{theorem}

The constant in the bound on the remainder is \(12+384/\gamma^4\) for \(\gamma=(1-\rho)/8\). The verifier for the sampled words comes from a proof of proximity for the image of \(W\) under
the sampled parity checks, which has a local presentation built from the circuit of \(W\).

The amplifier first samples parities with a controlled linear loss, then adds a proof of
proximity for the common language, and finally writes every test as unweighted local equations.
Applied to the base instance with a vanishing fraction \(|T|/m=\Theta(m^{-1/22})\), it gives a
constant gap on a fixed host.

\begin{corollary}[{{A shrinking-gap application}}]\label{cor-bounded-independence-lower-bounds-shrinking}
(Corollary 5.2 of the companion paper) Fix \(0<\rho<1\). There are polynomial-size fixed
hosts of unweighted quadratic checks, with failure at least \(v\) everywhere, on which certifying
failure at least \(u\) needs linear and semidefinite formulations of size \(\exp(\Omega(m^{41/44}))\),
where \(m\) is the number of equations of the base instance and \(0<u<v<1\) do not depend on \(m\).
Both estimates persist if the certificate \(u\) is replaced by \(au\) for any fixed \(0<a\le1\).
\end{corollary}

The exponent comes from the vanishing-fraction bound of
\autoref{cor-bounded-independence-lower-bounds-linked} at \(a=1/22\), where \(1-3a/2=41/44\).

\subsection{Which matrices admit a local gap reduction?}

The distance construction starts from much more structure than an arbitrary hard matrix. A
\emph{strong local gap reduction} writes a nonnegative matrix \(S\) as
\(S_{xy}=P_{xy}(F_x(E(y))-c_x)+R_{xy}\) with cheap \(P,R\), a common encoding \(E\) and local costs
\(F_x\) that exceed \(c_x\) by a constant \(g>0\) on \emph{every} input. A matrix is \emph{cheap} if it has
polynomial nonnegative rank.

\begin{theorem}[{{Affine feature characterization}}]\label{thm-bounded-independence-lower-bounds-characterization}
(Theorem 6.2 of the companion paper) For a fixed host and for row-dependent costs, and
for both multiplier conventions, the following are equivalent.

\begin{enumerate}
\item \(S\) admits a strong local gap reduction.
\item There are cheap \(P,R\), polynomially many sign features \(s:Y\to\{-1,1\}^p\), a set
\(W\supseteq s(Y)\) given by a polynomial-size existential circuit, and affine forms
\(G_x(v)=b_x+\sum_ja_{xj}v_j\) with \(S_{xy}=P_{xy}G_x(s(y))+R_{xy}\) and \(G_x\ge\gamma>0\) on all of
\(W\), with a constant \(\gamma\) and coefficients bounded by \(\max_x(|b_x|+\sum_j|a_{xj}|)\le1\) for
row-dependent costs and \(\max_x|b_x|+\sum_j\max_x|a_{xj}|\le1\) for a fixed host.
\item A reduction exists to polynomially many unweighted quadratic equations over \(\mathbb F_2\), each
on at most three bits, with a common constant threshold and a constant margin; for a fixed host
only unary answers change.
\end{enumerate}
\end{theorem}

The positivity condition is on \emph{all} of \(W\): a truth table on the encoded columns alone does not
ensure that an assignment outside the encoding is costly.

\subsection{Why approximate nonnegative rank is insufficient}

The boundary of the characterization is genuine for the exact multiplier-and-remainder
architecture. A strong local gap reduction always yields good one-sided approximations; the
converse fails.

\begin{proposition}[{{Necessary precision profile}}]\label{prop-bounded-independence-lower-bounds-precision}
(Proposition 7.1 of the companion paper) Let \(S=P\circ(F(E)-c)+R\) with \(0\le F\le1\),
\(c\le1\) and \(F(E)-c\ge g>0\), and let \(p_*\ge1\) bound both \(\operatorname{rank}_+F(E)\) and
\(\operatorname{rank}_+(1-F(E))\). For each integer \(k\ge1\) there is \(D\ge0\) such that
\[
\lemmatafit{D\le g^{-1}e^{-2kg^2}S,\qquad
\max\{\operatorname{rank}_+(S+D),\operatorname{rank}_+D\}\le\operatorname{rank}_+R+\operatorname{rank}_+P\,(k+1)p_*^k.}
\]
\end{proposition}

The excess is \(D=P\circ\mathbb E(c-J/k)_+\) for a binomial count \(J\sim\operatorname{Bin}(k,F)\); Hoeffding's
inequality bounds it, and both expectations are sums of \(k+1\) row scalings of products
\(F^j(1-F)^{k-j}\).

\begin{corollary}[{{Polynomial precision profile}}]\label{cor-bounded-independence-lower-bounds-precision}
(Proposition 7.1 of the companion paper, in particular) If the four ranks are at most \(n^e\)
for some \(n\ge2\), then for every \(0<\varepsilon\le1\) there is \(0\le D\le\varepsilon S\) with both
ranks at most \(n^{c(1+\log(1/\varepsilon))}\), where \(c\) depends only on \(e\) and \(g\).
\end{corollary}

\begin{proposition}[{{A stronger condition on fixed lists}}]\label{prop-bounded-independence-lower-bounds-fixed}
(Proposition 7.2 of the companion paper) Suppose the cost of every row is the failure
fraction of an equally weighted fixed list of \(m\) tests whose requested bits vary: test \(i\) has a
common answer on each column and each row requests a bit. Let \(S=P\circ(F-c)+R\) with \(F-c\ge g\),
\(0<g\le1\), and \(0<\varepsilon\le1\). With
\[
\lemmatafit{k=\left\lceil\frac{\log(2/(g\varepsilon))}{2g^2}\right\rceil,\qquad
L=\left\lceil\frac{4(m+1)}{g^2\varepsilon^2}\right\rceil,}
\]
there is \(0\le D\le\varepsilon S\) with
\(\max\{\operatorname{rank}_+(S+D),\operatorname{rank}_+D\}\le\operatorname{rank}_+R+\operatorname{rank}_+P\,mL2^k\).
\end{proposition}

The proof draws \(L\) uniform \(k\)-tuples of positions and uses all \(m\) cyclic translates of each: on
every translated orbit the observed failure fraction has mean exactly the failure density, and
Hoeffding's inequality with a union bound over all \(2^m\) failure vectors gives one sample that
works for all of them. Grouping the columns by the \(k\) answers costs at most \(2^k\) terms.

Constant relative accuracy, however, can erase precisely the information used by a signed
witness, and an information obstruction shows that some matrices admit no strong local gap
reduction even though they are well approximated. Write \(t=\langle x,y\rangle\) for rows and columns
\(x,y\in\{0,1\}^n\) and consider \(S=C+(1-t)^2\) for a positive integer \(C\).

\begin{lemma}[{{Local information obstruction}}]\label{lem-bounded-independence-lower-bounds-information}
(Lemma 7.3 of the companion paper) Suppose that on the full cube
\[
\lemmatafit{U(x,y)=\sum_{l=1}^r A_l(x)B_l(y)\sum_{j=1}^p w_{lj}(x)z_{lj}(y),}
\]
where \(A_l,B_l\ge0\), \(w_l(x)\) is a probability vector, \(z_{lj}\in\{-1,1\}\), and the inner mean is
nonnegative for each \(l,x,y\). Suppose \(K>0\) and \(\sum_lA_l(x)B_l(y)\le K\) for disjoint \(x,y\). If at
every position, for all disjoint inputs with bits \(a,b\) inserted there, always
\(U_{10}+U_{01}-U_{00}-U_{11}\ge\Delta\), then
\[
\lemmatafit{\log(1+2rp)\ge n\Delta/(160K).}
\]
\end{lemma}

The proof runs the experiment on disjoint inputs built from uniform owner and data bits, bounds
the information of each data bit by squared Hellinger distances through a four-point inequality,
and sums the information over the positions.

\begin{theorem}[{{Fixed relative accuracy does not suffice}}]\label{thm-bounded-independence-lower-bounds-coarse}
(Theorem 7.4 of the companion paper) Let \(C=\lceil n^{1/4}\rceil\). For every fixed \(\varepsilon>0\)
and all large \(n\) there is \(S\le Z\le(1+\varepsilon)S\) with \(\operatorname{rank}_+Z\le1+n^2\). Yet
every \(S\le Z\le(1+1/(4C))S\) has \(\operatorname{rank}_+Z\ge\exp(cn^{3/4})\) for a constant \(c>0\)
and all large \(n\), and \(S\) admits no polynomial strong local gap reduction.
\end{theorem}

\begin{theorem}[{{Even the general precision profile does not suffice}}]\label{thm-bounded-independence-lower-bounds-profile}
(Theorem 7.5 of the companion paper) Let \(n=2^h\) and \(C=\lceil n/h^2\rceil\). There is a constant
\(c_0\) such that for every \(0<\varepsilon\le1\) there is \(0\le D\le\varepsilon S\) with
\[
\lemmatafit{\max\{\operatorname{rank}_+(S+D),\operatorname{rank}_+D\}\le n^{c_0(1+\log(1/\varepsilon))}.}
\]
Nevertheless \(S\) admits no polynomial strong local gap reduction, and
\(\operatorname{rank}_+S=\exp(\Theta(\log^2n))\).
\end{theorem}

The upper bounds come from the coarse approximation \(Z=S+2t=C+1+t^2\), of nonnegative rank at most
\(1+n^2\), and from an exact factorization: identifying the coordinates with the field with \(n\)
elements and moving a fixed set of \(h^2\) coordinates by all affine maps reproduces the first two
moments of a uniform sample, which writes \(S\) as an average of \(n(n-1)\) nonnegative functions of
\(2^{h^2}\) column classes each.

\subsection{Beyond linear images: block mixtures}

The amplifier needs only a common verifiable language, not a linear map. It also handles
objectives on different supports, if each block's normalized distance is clipped at one: parity
sees at most one bit from each sampled mask, so only the part of the promise that survives
clipping can be priced.

\begin{theorem}[{{Block mixtures}}]\label{thm-bounded-independence-lower-bounds-mixtures}
(Theorem 8.1 of the companion paper) Let \(v_j(y)\) be polynomially many binary blocks of
polynomial lengths \(m_j\) whose joint image lies in a common set \(W\) accepted by a polynomial-size
existential circuit. Fix \(1\le d_j\le m_j\). Rows choose words \(u_{xj}\) and probabilities \(w_{xj}\);
write \(a_{xj}(z)=\operatorname{ham}(u_{xj},z_j)/d_j\). Suppose that on every \(z\in W\) and every row
\[
\lemmatafit{\sum_jw_{xj}\min\{a_{xj}(z),1\}\ge\beta>\rho>0}
\]
for fixed constants \(\beta\) and \(\rho\). Then \(S_{xy}=\sum_jw_{xj}a_{xj}(v(y))-\rho\) has a scalar
reduction to constant-gap unweighted quadratic costs with polynomial additive overhead.
\end{theorem}

In each block, masks sampled at rate \(a/d_j\), \(a=(\beta-\rho)/8\), see at least
\(a\min\{a_{xj},1\}-2a^2\) odd parities on every word and touch every coordinate at density at most
\((a+a^2)/d_j\). The loss identity then writes \((1+a)a\,S\) as an affine function of the common column
parities, positive on all of \(W\), plus a cheap nonnegative defect, and the characterization theorem
compiles this affine feature representation.

\subsection{Applications of the amplified gap}

\begin{theorem}[{{Metric TSP via amplification}}]\label{thm-bounded-independence-lower-bounds-amplified-tsp}
(Theorem 9.1 of the companion paper) There are a fixed \(\alpha_0>1\) and \(\kappa>0\) such
that for all large \(m\) there is a number \(N\) of cities with \(m\le N\le\operatorname{poly}(m)\) for
which, for every \(1\le\alpha\le\alpha_0\), every common \(\alpha\)-approximate linear program for
symmetric \((1,2)\)-TSP on \(N\) cities has at least \(\exp(\kappa m^{41/44})\) inequalities, and
every \(\alpha\)-approximate semidefinite formulation has size at least \(\exp(\kappa m^{41/44})\). In
particular, the size is \(\exp(N^{\Omega(1)})\). This also holds for general symmetric metric TSP.
\end{theorem}

The price of every tour already includes \(N\), so a simulation that adds one unit per violated
check cannot by itself turn \(o(m)\) violations into a constant ratio; the proof of proximity
changes the scale of the violations before the cities are paid for. The simulation itself is
linear (Lemma 9.2): a fixed list of \(Q\) ternary predicates becomes \((1,2)\)-metrics on
\(Q\le N\le BQ\) cities and common tours whose cost is \(N\) plus the number of failed predicates.
This result is weaker than the direct analysis of selected tours, without amplification, which
reaches the factor \(1.0088\) with size \(\exp(\Omega(N))\)
(\autoref{thm-bounded-independence-lower-bounds-tsp}); it is included as a nice application of gap
amplification.

\begin{theorem}[{{Further applications}}]\label{thm-bounded-independence-lower-bounds-targets}
(Theorem 10.1 of the companion paper) There are families with the following common
linear and semidefinite lower bounds of size \(\exp(\kappa m^{41/44})\), \(\kappa>0\), at the factors
indicated and all smaller factors down to one, where \(0<u<v<1\) are the constants of the
amplifier:

\begin{center}
\lemmatatable{ll}{>{\raggedright\arraybackslash}Xl}{
\hline
Family & Factor \\ \hline
Binary-weight independent set, clique and vertex cover on fixed graphs & \lemmatacellmath{1+(v-u)/8} \\
Binary-weight frequency-two set cover and pair hitting set on fixed systems & \lemmatacellmath{1+(v-u)/8} \\
Max-3-SAT with \lemmatacellmath{8Q} clauses; binary-weight Max-3-SAT on a fixed list & \lemmatacellmath{(8-u)/(8-v)} \\
\hline
}
\end{center}
\end{theorem}

At a smaller factor the formulations approximate the optimum within that factor; such a
formulation also certifies the guarantees used at the factor indicated. These bounds are weaker than those of the direct reductions in the \hyperref[lemmata-page-applications]{applications},
since gap amplification weakens the size lower bounds. They are cleaner, however: they follow
directly from gap amplification, as an alternative approach, for every target that can simulate
local equations exactly.

\paragraph{Note.} Presents and formalizes the results of two papers by Nico Pelleriti and Sebastian Pokutta: the main paper \citet{pelleriti2026exponential}, on lower bounds for linear and semidefinite formulations and their approximations via bounded independence, and the companion (PCP) paper \citet{pelleriti2026formulation}, on formulation-preserving gap amplification. Both papers are being submitted to arXiv; their arXiv identifiers will be added here once they are available.

\paragraph{Acknowledgements.} This research was conducted in the context of the Agentic AI in Mathematics (EF-LiOpt-3) project at the Berlin Mathematics Research Center MATH\(^+\) (EXC-2046/2, project ID 390685689), funded by the Deutsche Forschungsgemeinschaft (DFG, German Research Foundation) under Germany's Excellence Strategy. This work has been partially supported by OpenAI's Academic Researchers program.

\paragraph{AI disclosure.} Generative AI was used extensively in this work. The original lower bound argument was collaboratively developed by multiple AI agents working in a shared workspace under the direction of and in close interaction with the authors; the agents included Claude Opus 5.5 (Anthropic), Claude Fable 5.2 (Anthropic), GPT-6.2 Astra and GPT-6.3 (OpenAI). The Lean formalization was developed by AI agents and replayed independently by a further agent. The first version of the papers and of this entry was drafted with the help of Claude Opus 5.5 from the audited arguments and the formalization, and the authors edited and reviewed the mathematical arguments and formal statements. The authors then edited the text heavily and rewrote large parts of it in their own style. The authors take responsibility for the final content, including material developed with the aid of generative AI.

\section*{Lemmata provenance}
This manuscript is a static export of \href{https://lemmata.iol.berlin/abs/2612.00035}{the canonical entry (lemmata:2612.00035)}.
Lemmata checked the formal statements in Lean's kernel in this published snapshot;
that check is not a verification of the prose. The pinned manuscript source (\href{https://github.com/ZIB-IOL/lemmata/blob/71b3684cbf67712fa6fd1c6bfa87f85bc6df1d50/docs/bounded-independence-lower-bounds/index.md}{\texttt{index.md}}, \href{https://github.com/ZIB-IOL/lemmata/blob/71b3684cbf67712fa6fd1c6bfa87f85bc6df1d50/docs/bounded-independence-lower-bounds/method.md}{\texttt{method.md}}, \href{https://github.com/ZIB-IOL/lemmata/blob/71b3684cbf67712fa6fd1c6bfa87f85bc6df1d50/docs/bounded-independence-lower-bounds/base-instance.md}{\texttt{base-instance.md}}, \href{https://github.com/ZIB-IOL/lemmata/blob/71b3684cbf67712fa6fd1c6bfa87f85bc6df1d50/docs/bounded-independence-lower-bounds/applications.md}{\texttt{applications.md}}, \href{https://github.com/ZIB-IOL/lemmata/blob/71b3684cbf67712fa6fd1c6bfa87f85bc6df1d50/docs/bounded-independence-lower-bounds/amplification.md}{\texttt{amplification.md}})
and the Lean files below are from release commit \texttt{71b3684cbf67}.
The web verification panel and embedded Lean listings are not reproduced here.
This export retains the entry's \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0} license and contributor credit.
\begin{itemize}
\item \href{https://github.com/ZIB-IOL/lemmata/blob/71b3684cbf67712fa6fd1c6bfa87f85bc6df1d50/lean/Lemmata/BoundedIndependence/Method/Chosen.lean}{\texttt{lean/\allowbreak{}Lemmata/\allowbreak{}BoundedIndependence/\allowbreak{}Method/\allowbreak{}Chosen.\allowbreak{}lean}}
\item \href{https://github.com/ZIB-IOL/lemmata/blob/71b3684cbf67712fa6fd1c6bfa87f85bc6df1d50/lean/Lemmata/BoundedIndependence/Method/Printed.lean}{\texttt{lean/\allowbreak{}Lemmata/\allowbreak{}BoundedIndependence/\allowbreak{}Method/\allowbreak{}Printed.\allowbreak{}lean}}
\item \href{https://github.com/ZIB-IOL/lemmata/blob/71b3684cbf67712fa6fd1c6bfa87f85bc6df1d50/lean/Lemmata/BoundedIndependence/Method/Blocks.lean}{\texttt{lean/\allowbreak{}Lemmata/\allowbreak{}BoundedIndependence/\allowbreak{}Method/\allowbreak{}Blocks.\allowbreak{}lean}}
\item \href{https://github.com/ZIB-IOL/lemmata/blob/71b3684cbf67712fa6fd1c6bfa87f85bc6df1d50/lean/Lemmata/BoundedIndependence/Main.lean}{\texttt{lean/\allowbreak{}Lemmata/\allowbreak{}BoundedIndependence/\allowbreak{}Main.\allowbreak{}lean}}
\item \href{https://github.com/ZIB-IOL/lemmata/blob/71b3684cbf67712fa6fd1c6bfa87f85bc6df1d50/lean/Lemmata/BoundedIndependence/Paper/Layered.lean}{\texttt{lean/\allowbreak{}Lemmata/\allowbreak{}BoundedIndependence/\allowbreak{}Paper/\allowbreak{}Layered.\allowbreak{}lean}}
\item \href{https://github.com/ZIB-IOL/lemmata/blob/71b3684cbf67712fa6fd1c6bfa87f85bc6df1d50/lean/Lemmata/BoundedIndependence/HighRate/Strings.lean}{\texttt{lean/\allowbreak{}Lemmata/\allowbreak{}BoundedIndependence/\allowbreak{}HighRate/\allowbreak{}Strings.\allowbreak{}lean}}
\item \href{https://github.com/ZIB-IOL/lemmata/blob/71b3684cbf67712fa6fd1c6bfa87f85bc6df1d50/lean/Lemmata/BoundedIndependence/Paper/Seed.lean}{\texttt{lean/\allowbreak{}Lemmata/\allowbreak{}BoundedIndependence/\allowbreak{}Paper/\allowbreak{}Seed.\allowbreak{}lean}}
\item \href{https://github.com/ZIB-IOL/lemmata/blob/71b3684cbf67712fa6fd1c6bfa87f85bc6df1d50/lean/Lemmata/BoundedIndependence/Paper/OneMatrix.lean}{\texttt{lean/\allowbreak{}Lemmata/\allowbreak{}BoundedIndependence/\allowbreak{}Paper/\allowbreak{}OneMatrix.\allowbreak{}lean}}
\item \href{https://github.com/ZIB-IOL/lemmata/blob/71b3684cbf67712fa6fd1c6bfa87f85bc6df1d50/lean/Lemmata/BoundedIndependence/Paper/Split.lean}{\texttt{lean/\allowbreak{}Lemmata/\allowbreak{}BoundedIndependence/\allowbreak{}Paper/\allowbreak{}Split.\allowbreak{}lean}}
\item \href{https://github.com/ZIB-IOL/lemmata/blob/71b3684cbf67712fa6fd1c6bfa87f85bc6df1d50/lean/Lemmata/BoundedIndependence/Paper/Pullback.lean}{\texttt{lean/\allowbreak{}Lemmata/\allowbreak{}BoundedIndependence/\allowbreak{}Paper/\allowbreak{}Pullback.\allowbreak{}lean}}
\item \href{https://github.com/ZIB-IOL/lemmata/blob/71b3684cbf67712fa6fd1c6bfa87f85bc6df1d50/lean/Lemmata/BoundedIndependence/Paper/Amplify.lean}{\texttt{lean/\allowbreak{}Lemmata/\allowbreak{}BoundedIndependence/\allowbreak{}Paper/\allowbreak{}Amplify.\allowbreak{}lean}}
\item \href{https://github.com/ZIB-IOL/lemmata/blob/71b3684cbf67712fa6fd1c6bfa87f85bc6df1d50/lean/Lemmata/BoundedIndependence/Paper/Shrinking.lean}{\texttt{lean/\allowbreak{}Lemmata/\allowbreak{}BoundedIndependence/\allowbreak{}Paper/\allowbreak{}Shrinking.\allowbreak{}lean}}
\item \href{https://github.com/ZIB-IOL/lemmata/blob/71b3684cbf67712fa6fd1c6bfa87f85bc6df1d50/lean/Lemmata/BoundedIndependence/LPPCP/Frontier/Equivalence.lean}{\texttt{lean/\allowbreak{}Lemmata/\allowbreak{}BoundedIndependence/\allowbreak{}LPPCP/\allowbreak{}Frontier/\allowbreak{}Equivalence.\allowbreak{}lean}}
\item \href{https://github.com/ZIB-IOL/lemmata/blob/71b3684cbf67712fa6fd1c6bfa87f85bc6df1d50/lean/Lemmata/BoundedIndependence/Paper/Obstruction.lean}{\texttt{lean/\allowbreak{}Lemmata/\allowbreak{}BoundedIndependence/\allowbreak{}Paper/\allowbreak{}Obstruction.\allowbreak{}lean}}
\item \href{https://github.com/ZIB-IOL/lemmata/blob/71b3684cbf67712fa6fd1c6bfa87f85bc6df1d50/lean/Lemmata/BoundedIndependence/Paper/Separations.lean}{\texttt{lean/\allowbreak{}Lemmata/\allowbreak{}BoundedIndependence/\allowbreak{}Paper/\allowbreak{}Separations.\allowbreak{}lean}}
\item \href{https://github.com/ZIB-IOL/lemmata/blob/71b3684cbf67712fa6fd1c6bfa87f85bc6df1d50/lean/Lemmata/BoundedIndependence/Paper/Profile.lean}{\texttt{lean/\allowbreak{}Lemmata/\allowbreak{}BoundedIndependence/\allowbreak{}Paper/\allowbreak{}Profile.\allowbreak{}lean}}
\item \href{https://github.com/ZIB-IOL/lemmata/blob/71b3684cbf67712fa6fd1c6bfa87f85bc6df1d50/lean/Lemmata/BoundedIndependence/Paper/FixedList.lean}{\texttt{lean/\allowbreak{}Lemmata/\allowbreak{}BoundedIndependence/\allowbreak{}Paper/\allowbreak{}FixedList.\allowbreak{}lean}}
\item \href{https://github.com/ZIB-IOL/lemmata/blob/71b3684cbf67712fa6fd1c6bfa87f85bc6df1d50/lean/Lemmata/BoundedIndependence/Paper/Mixtures.lean}{\texttt{lean/\allowbreak{}Lemmata/\allowbreak{}BoundedIndependence/\allowbreak{}Paper/\allowbreak{}Mixtures.\allowbreak{}lean}}
\item \href{https://github.com/ZIB-IOL/lemmata/blob/71b3684cbf67712fa6fd1c6bfa87f85bc6df1d50/lean/Lemmata/BoundedIndependence/Paper/GeneralMetric.lean}{\texttt{lean/\allowbreak{}Lemmata/\allowbreak{}BoundedIndependence/\allowbreak{}Paper/\allowbreak{}GeneralMetric.\allowbreak{}lean}}
\item \href{https://github.com/ZIB-IOL/lemmata/blob/71b3684cbf67712fa6fd1c6bfa87f85bc6df1d50/lean/Lemmata/BoundedIndependence/Paper/SmallerFactors.lean}{\texttt{lean/\allowbreak{}Lemmata/\allowbreak{}BoundedIndependence/\allowbreak{}Paper/\allowbreak{}SmallerFactors.\allowbreak{}lean}}
\end{itemize}

\end{document}